\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amssymb,amsfonts,amsmath,amsthm}
\usepackage{anysize}
\usepackage{color,mathrsfs,txfonts,latexsym,indentfirst,microtype}
\usepackage{needspace}
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{
colorlinks=true,
linkcolor=blue,
citecolor=blue,
urlcolor=blue,
linktoc=all,
pdftitle={A rational Hall theorem with a common enlarged denominator},
pdfauthor={Ziming Wang},
pdfsubject={A rational Hall theorem with a common enlarged denominator},
pdfkeywords={Finite continued fractions, bounded partial quotients, rational sums, modular surface, congruence subgroups}
}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\AtBeginDocument{%
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}%
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\HH}{\mathbb H}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\Y}{\mathcal Y}
\newcommand{\D}{\mathcal D}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ang}{\measuredangle}
\newcommand{\den}{\operatorname{den}}
\newcommand{\area}{\operatorname{area}}

\newcommand{\arsinh}{\operatorname{arsinh}}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}

\begin{document}
\title{\bfseries\Large A rational Hall theorem with a common enlarged denominator%
\footnotetext{\hspace{-0.35cm}2020 \textit{Mathematics Subject Classification}.
Primary 11A55. Secondary 11B13, 11J70, 20H10.\endgraf
\textit{Key words and phrases.}\ Finite continued fractions, bounded partial quotients,
rational sums, modular surface, congruence subgroups.}}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\maketitle
\vspace{-0.8cm}
\begin{center}
\begin{minipage}{13cm}
{\small\textbf{Abstract}\quad
Every rational $b/q$ in $[2/5,5/3]$ is a sum of two positive rationals with
uniformly bounded partial quotients and the same reduced denominator, which
can be taken at most $C_\varepsilon q^{2+\varepsilon}$ for any fixed
$\varepsilon>0$ with a corresponding digit bound. This answers the variable-denominator
question of Kenyon recorded by Bourgain \cite[p.~728]{Bourgain}.
For sufficiently large $X\ge q^{1+\varepsilon}$, we give a power-saving
exceptional set for two summands and prove a three-summand result for every
target with common denominator at most $X$. The proof pairs paths from
different starting points on one congruence cover. The question prescribing the original denominator
$q$ remains open here.
}
\end{minipage}
\end{center}

\begingroup
\fontsize{10pt}{11.5pt}\selectfont
\makeatletter
\renewcommand*\l@section[2]{%
\addpenalty{-\@highpenalty}\vskip 5pt\relax
\begingroup\bfseries\@dottedtocline{1}{0pt}{1.5em}{#1}{#2}\endgroup}
\makeatother
\tableofcontents
\endgroup

\Needspace{14\baselineskip}
\section{Introduction}
\subsection{Background and motivation}
For a rational $x$ write
$$
 x=[a_0;a_1,\ldots,a_k],\quad
 a_0\in\Z,\quad a_i\ge1\ (1\le i\le k),\quad a_k\ge2\ (k\ge1).
$$
Let $M(x)$ be the largest of $a_1,\ldots,a_k$, with $M(x)=0$ for integers,
and let $\den(x)$ be the positive denominator in lowest terms.
The integer part plays no role in $M$.

Hall's theorem \cite{Hall} gives real summands with small partial quotients.
When the target is rational, the two continued fractions supplied by a real
sum theorem may both be infinite. Bourgain \cite[pp.~727--728]{Bourgain},
crediting Kenyon, distinguished two questions about finite expansions.
For $r=b/q$ in a suitable interval, one asks for a bounded number of positive
summands $b_i/q$ with uniformly bounded partial quotients. The other allows
arbitrary rational summands and asks whether two suffice.
Bourgain's Proposition~1 gives a signed decomposition of a rational in $(0,1)$
with total partial quotient sum $O(\log q)$.
We answer the second question and study how close the common denominator
can be to $q$.

\subsection{Main results}
\begin{theorem}\label{thm:hall}
For each $0<\varepsilon\le1$ there are constants $A,C,c>0$ depending only
on $\varepsilon$ with the following property. For every reduced rational
$r=b/q\in[2/5,5/3]$ and every $X\ge(2q)^C$ there are at least
$cX^{2-\varepsilon}$ distinct ordered representations
$$
 r=x+y,\quad x,y\in\Q\cap(0,1),\quad |x-r/2|\le1/25
$$
such that
$$
 M(x),M(y)\le A,\quad \den(x)=\den(y)=D,\quad 3q^2\mid D,\quad D\le X .
$$
\end{theorem}

The denominator varies among the representations. Theorem~\ref{thm:power}
below gives the smaller height bound $O_\varepsilon(q^{2+\varepsilon})$ for a
single representation, retaining $q\mid D$. Fixing $\varepsilon=1/2$ gives
absolute bounds for the digits. The interval in Theorem~\ref{thm:hall}
contains $(\sqrt2-1,4\sqrt2-4)$, the interval in Bourgain's discussion of Hall's
theorem. There are only $O(X^2)$ possible first summands even with no digit
condition.

\subsubsection*{Simultaneous translates}
Write $\{t\}=t-\lfloor t\rfloor$. We prove the following more general statement.

\begin{theorem}\label{thm:many}
Fix an integer $m\ge1$, $0<\ell<1$, and $0<\varepsilon\le1$.
There are $A,C,c>0$ depending only on these parameters such that for every
integer $q\ge1$, all $r_1,\ldots,r_m\in q^{-1}\Z$, every closed interval
$J\subset(0,1)$ of length $\ell$, and $X\ge(2q)^C$, at least
$cX^{2-\varepsilon}$ distinct rationals $x\in J$ satisfy the following conditions.
The $m+1$ numbers
$$
 x,\ \{r_1-x\},\ldots,\{r_m-x\}
$$
are in $(0,1)$, have a common reduced denominator $D\le X$ divisible by $3q^2$,
and each has $M$ at most $A$.
\end{theorem}

Take $m=1$ and $J=[r/2-1/25,r/2+1/25]$. Both $J$ and $r-J$ lie in $(0,1)$
for the stated range of $r$. Thus Theorem~\ref{thm:many} gives
Theorem~\ref{thm:hall}. Integer translates of that interval of targets cover
$\R$. Absorbing an integer into one summand gives the next consequence.

\begin{corollary}\label{cor:lucas}
There is an absolute $A$ such that every rational is a sum of two rationals
with $M\le A$ and unbounded common reduced denominators.
\end{corollary}

Lucas \cite[pp.~C930--C932]{Lucas} asked for two finite expansions with
digits at most four after the integer parts, and conjectured infinitely many
representations. His convention permits a final one, whose removal may
raise the preceding digit to five. We leave the bound four in his convention
undecided. In the direction of denominators divisible by a
prescribed prime, Moshchevitin and Shkredov \cite{MS} found a single rational
with bounded digits and denominator polynomial in the prime, including a
version with digit bound two. Here the same denominator supports a prescribed
additive relation. No assertion about an individual prescribed denominator
follows.

\subsubsection*{Smaller heights}
For $0<\varepsilon<1/4$, sufficiently large $X$ and $q\le X^{1-\varepsilon}$, we prove a
two-summand result with denominator at most $X$ apart from
$O_\varepsilon(qX^{-\varepsilon/5})$ numerator classes
(Theorem~\ref{thm:near}). Three summands suffice for every numerator.
Theorem~\ref{thm:three} gives $\gg_\varepsilon X^{3-\varepsilon}/q$
such representations and allows the first reduced denominator to divide
the other two. In particular a common denominator of size
$O_\eta(q^{1+\eta})$ is possible for every fixed $\eta>0$.

\subsection{Organization}
On the upper half-plane each rational reflection $z\mapsto r_s-\bar z$
defines a second modular height. All these heights descend to one finite
cover. Starting at $i$, we take steps of a large fixed length up to an error
of one. We discard turns through a small interior angle and steps ending too
high in any cusp. A positive fraction of choices survives at every step.

Two paths meeting on the cover give a path from $i$ to $gi$ for a congruence
matrix $g$. To keep a lower bound for the angle at the join, we estimate the
part of the squared endpoint density coming from nearly equal incoming
directions by the squared density one step earlier. The resulting recurrence
uses only area and angular integration. The joined path stays near the
vertical geodesic from infinity to $g\infty$. Heights on a finite segment of
that line bound all the partial quotients, including the last one.

\subsection{Notation}
We use curvature $-1$ on $\HH=\{z\in\mathbb C:\Im z>0\}$, with distance $d$
and area element $dz=du\,dv/v^2$ for $z=u+iv$. Angles take values in $[0,\pi]$.
The notation $U\ll V$ means $|U|\le C_0 V$. An unspecified constant may
depend on the fixed $m,\ell,\varepsilon$, but never on $q$, the shifts or $X$.
We write $U\sim V$ for two-sided comparability of positive quantities.

\section{Simultaneous height bounds}\label{sec:height}
\subsection{The congruence cover}
Set $o=i$, $R_s z=r_s-\bar z$ for $1\le s\le m$, and $R_0 z=z$.
Let $G=\Gamma(3q^2)$ be the principal congruence subgroup of $\SL(\Z)$.
For $g=\left(\begin{smallmatrix}a&b\\c&d_0\end{smallmatrix}\right)\in G$,
the action of $R_sgR_s^{-1}$ for $s\ge1$ is given by
\begin{equation}\label{eq:conjug}
 \begin{pmatrix}
 a-r_sc & r_s(d_0-a)+r_s^2 c-b\\
 -c & d_0+r_sc
 \end{pmatrix}\in\SL(\Z).
\end{equation}
Indeed $3q^2$ divides $c$ and $d_0-a$. In particular the function
$$
 H(z)=\max_{0\le s\le m}\Y(R_s z),\quad
 \Y(z)=\max_{(h,k)\in\Z^2,\ \gcd(h,k)=1}
             \frac{\Im z}{|hz+k|^2}
$$
is $G$-invariant, since $\Y(z)=\sup_{\gamma\in\SL(\Z)}\Im(\gamma z)$.
Each maximum exists by discreteness of the associated lattice.
We have $H(o)=1$, and $\log H$ is 1-Lipschitz since $\log\Im z$ is
1-Lipschitz and all transformations involved are isometries.

Let $\D$ be a fundamental domain for $G$ on $\HH$, ignoring null boundaries.
Its area $V$ is $\ll(2q)^6$. Indeed, $\SL(\Z)$ has finite covolume, and
$|\SL(\Z/t\Z)|\le t^3$ by counting primitive bottom rows and their lifts.
The action of $G$ has no stabilizers in $\HH$. For example, a matrix
$I+3B$ of determinant one has trace $2-9\det B$, which excludes nontrivial
elliptics and $-I$. The points $go$ for $g\in G$ are uniformly separated,
since $2\cosh d(i,gi)$ is the sum of the squares of the four entries of $g$.

\subsection{One step from a point of bounded height}
Fix $L\ge2$ and put $K=e^{L+3}$. We call $z$ admissible if $H(z)\le K$.

\begin{lemma}\label{lem:height}
From any admissible point and for each $t\in[L,L+1]$, the proportion of
directions in which a step of length $t$ ends at an inadmissible point
is at most $(m+1)e^{-L/2}$.
\end{lemma}

\begin{proof}
For one height write the starting point as $h i$ with $h\in\SL(\R)$.
Then $\Y(hi)$ is the reciprocal of the squared shortest nonzero vector length
of the lattice $\Z^2h$. A uniformly directed step ends at $hka_t i$, where
$k$ is a uniform rotation and $a_t=\operatorname{diag}(e^{t/2},e^{-t/2})$.
The rotation parameter covers the directions twice, preserving their
normalized distribution. If the new height exceeds $K$, a primitive row
$v\in\Z^2 h$ satisfies
$$
 \|v\|<e^{t/2}/\sqrt K\le e^{-1},\quad
 |(vk)_1|< e^{-t/2}/\sqrt K.
$$
There is at most one candidate up to sign because two independent lattice
vectors have determinant of absolute value at least one. Also
$\|v\|\ge1/\sqrt K$ by admissibility. The second inequality thus holds for
at most $(2/\pi)\arcsin(e^{-t/2})\le e^{-t/2}$ of all directions.
Apply this to every $R_s z$ and take the union bound.
\end{proof}

\subsection{Finite continued fractions}
The elementary height criterion we need includes rational endpoints.

\begin{lemma}\label{lem:cf}
For $x\in(0,1)\cap\Q$ with reduced denominator $D$ one has
$$
 M(x)\le 2\sup_{D^{-2}\le t\le1}\Y(x+it).
$$
\end{lemma}

\begin{proof}
Let $p_j/q_j$ be any convergent preceding the final one, including $0/1$.
The determinant formula for convergents, applied with the remaining complete
quotient, gives $|x-p_j/q_j|\le 1/(a_{j+1}q_j^2)$.
Its left side is at least $1/(Dq_j)\ge D^{-2}$ by distinctness.
Set $t=|x-p_j/q_j|$. The row $(q_j,-p_j)$ gives
$$
 \Y(x+it)\ge\frac{1}{2q_j^2t}\ge\frac{a_{j+1}}2 .
$$
This covers every positive-index digit.
\end{proof}

\section{Paths returning at a definite angle}\label{sec:collision}
\subsection{Endpoint densities}
Fix $0<\theta<1/10$ and take $L$ large enough that
$$
 1-\theta/\pi-(m+1)e^{-L/2}\ge\kappa,\quad \kappa=3/4.
$$
Write $J_0$ for the middle half of $J$. Starting at $o$, take successive
steps with transition density
$$
 P(z,u)=V_L^{-1}\ind_{\{L\le d(z,u)\le L+1\}},\quad
 V_L=2\pi(\cosh(L+1)-\cosh L).
$$
We work in the plane and use the quotient only when comparing endpoints.
Keep a path if every vertex is admissible, the first ray has ideal endpoint
in $J_0$, and at each interior vertex the angle between the rays to the
preceding and following vertices is at least $\theta$. The angle in this
condition is near $\pi$ for a path moving straight ahead. We retain the
original weights after discarding paths.

Denote by $v_j(z)$ the area density of the retained endpoints after $j$
steps in $\HH$. It is the integral of the product of the $j$ transition
densities and the indicated restrictions over all intermediate vertices.
Put
$$
 w_j(z)=\sum_{g\in G}v_j(gz),\quad E_j=\int_\D w_j(z)^2\,dz .
$$
The sums are locally finite. Since $H(o)=1$, every first step ends at an
admissible point. At $i$ the angular element for a real endpoint $t$ is
$2\,dt/(1+t^2)$. By Lemma~\ref{lem:height} and the angle restriction,
\begin{equation}\label{eq:mass}
 \int_\D w_j(z)\,dz\ge \nu\kappa^{j-1},\quad
 \nu=\frac{\ell}{4\pi},\quad E_j\ge\frac{\nu^2\kappa^{2j-2}}V .
\end{equation}
Also $E_1\ll1$ uniformly in $q,L$. In fact the number of $g$ with
$d(o,gz)\le L+1$ is $O(e^L)$ by packing fixed small balls about $g^{-1}o$.
Consequently $w_1\ll1$ and $\int_\D w_1\le1$.

For $j\ge2$, let $v_j(u,z)$ denote the joint density for the penultimate and
last vertices. Thus $\int_\HH v_j(u,z)\,du=v_j(z)$ and
$0\le v_j(u,z)\le v_{j-1}(u)P(u,z)$. The density
$$
 W_j(z,u)=\sum_{g\in G}v_j(gu,gz)
$$
satisfies
\begin{equation}\label{eq:W}
 \int_\HH W_j(z,u)\,du=w_j(z),\quad
 W_j(z,u)\le P(z,u)w_{j-1}(u).
\end{equation}
These identities count all lifts of the last edge. In particular, the
distance in the annulus is always the distance upstairs.

\subsection{A recurrence for pairs of paths}
For two points $u,v\ne z$ write $\ang_z(u,v)$ for the smaller angle at $z$.
Consider the integral
\begin{equation}\label{eq:collision}
 M_j=\int_\D\int_{\HH\times\HH}
 W_j(z,u)W_j(z,v)\ind_{\{\ang_z(u,v)\ge\theta\}}\,du\,dv\,dz.
\end{equation}
This is an integral of two densities at a common endpoint. The probability
that two independent continuous paths end at exactly the same point is zero.
To estimate the density integral we use the
following identity. For any nonnegative $G$-invariant function $F$,
\begin{equation}\label{eq:unfold}
 \int_\D\int_\HH P(z,u)F(u)\,du\,dz=\int_\D F(u)\,du .
\end{equation}
Indeed, partition the $u$-integral into translates of $\D$, translate both
variables back, and then integrate in $z$ over the plane.

\begin{lemma}\label{lem:rec}
For $j\ge2$,
$$
 M_j\le E_j\le E_{j-1},\quad
 E_j\le M_j+(\theta/\pi) E_{j-1}.
$$
\end{lemma}

\begin{proof}
Use \eqref{eq:W}, Jensen's inequality in the probability measure $P(z,u)\,du$,
and \eqref{eq:unfold} to bound $E_j$ by $E_{j-1}$. Without the angle restriction
the integral in \eqref{eq:collision} equals $E_j$. On its complement use
\eqref{eq:W} and
$$
 w_{j-1}(u)w_{j-1}(v)
 \le \tfrac12(w_{j-1}(u)^2+w_{j-1}(v)^2).
$$
For each fixed $u$ the $P(z,v)\,dv$ measure of directions within $\theta$
of the ray to $u$ is $\theta/\pi$. The symmetric term gives the same
bound. Now use \eqref{eq:unfold} with $F=w_{j-1}^2$.
\end{proof}

Choose $\rho=\varepsilon/10$ and take $\theta$ so small that
$(\theta/\pi)^\rho\le1/4$. For $n\ge3$ put $j_0=\lceil(1-\rho)n\rceil-1$.
Lemma~\ref{lem:rec} and \eqref{eq:mass} give
$$
 \frac{\nu^2\kappa^{2n-2}}{V}
 \le \sum_{j=j_0+1}^n(\theta/\pi)^{n-j} M_j + O(4^{-n}).
$$
Here $j_0\ge1$, and the initial density is needed only in $L^2$.
Since $\kappa^2>1/4$ and $V\ll(2q)^6$, when
$n\ge C_1\log(2q)$ for a sufficiently large constant there is an index
\begin{equation}\label{eq:goodj}
 (1-\rho)n\le j\le n,\quad M_j\gg (2q)^{-6}\kappa^{2n}.
\end{equation}
The sum of the geometric weights is bounded independently of $n$.

\subsection{Unfolding at the middle vertex}
Let $\mathcal B_j(g)$ be the set of tuples $(z_1,\ldots,z_{2j-1})$ in
$\HH^{2j-1}$ defining a path from $z_0=o$ to $z_{2j}=go$ with all the
step, height and interior angle restrictions above. Require the ray from
$o$ through $z_1$ to end in $J_0$, and the ray from $go$ through $z_{2j-1}$
to end in $gJ_0$. With product hyperbolic area denoted by $\operatorname{vol}$,
\begin{equation}\label{eq:paths}
 M_j=V_L^{-2j}\sum_{g\in G}\operatorname{vol}(\mathcal B_j(g)).
\end{equation}
To see this, expand the two sums in \eqref{eq:collision}. For endpoints
$h z$ and $h'z$, reverse the second path and apply $g=h(h')^{-1}$ to it.
The new path goes through $hz$ and ends at $go$. The common angle is the
angle at its middle vertex. For fixed $g$ one has $h'=g^{-1}h$, and
summing over $h$ carries the integral over $z\in\D$ to an integral over
the whole plane. The other $2j-2$ vertex integrals are unchanged by the
isometries. Reversing this operation recovers the two paths except for
null boundaries. There are $2j$ transition factors and only $2j-1$
vertices of integration.

\section{Rational endpoints and multiplicity}\label{sec:endpoints}
\subsection{Angles and distance to the vertical line}
Increase $L$ if necessary so that
\begin{equation}\label{eq:angle}
 \eta_L=2\arctan(e^{-L}\cot(\theta/4))<\min(\theta/4,\ell/8).
\end{equation}
For points $A,B$ at distance $s$ and an ideal point $\xi$, let
$\alpha=\ang_A(B,\xi)$ and $\beta=\ang_B(A,\xi)$. When $\beta>0$,
$$
 \tan(\alpha/2)=e^{-s}\cot(\beta/2).
$$
Sending the points to $i,e^s i$ gives the formula directly, with the
straight case obtained by continuity.

\begin{lemma}\label{lem:tube}
If $\mathcal B_j(g)$ is nonempty, then $x=g\infty$ and $g^{-1}\infty$
belong to $J$. Every vertex of every path in $\mathcal B_j(g)$ is at
distance at most
$$
 R_\theta=\arsinh(\cot(\theta/4))
$$
from the vertical line with real endpoint $x$.
\end{lemma}

\begin{proof}
Append the rays from $o$ to infinity and from $go$ to $g\infty$.
The endpoint angles are at least $\pi/2$ since $J_0\subset(0,1)$.
Starting with the last step and moving backwards, the angle formula
shows that the direction to $g\infty$ at each preceding vertex differs
from the forward edge direction by at most $\eta_L$. Indeed, after losing
$\eta_L$ at the next vertex the available angle there is still at least
$\theta/2$. Reverse the argument for the direction to infinity.
The two ideal endpoints therefore subtend an angle at least $\theta/2$
at every vertex, so they are distinct. At $i$ the angular distance from
$J_0$ to the complement of $J$ is at least $\ell/4$ by the angular element.
This proves $x\in J$, and reversing the path and applying $g^{-1}$ gives
$g^{-1}\infty\in J$. For a point $u+iv$ observing the endpoints $x,\infty$
at angle $\psi$, the distance $d_*$ to their line satisfies
$\sinh d_*=|u-x|/v=\cot(\psi/2)$. This proves the distance bound.
\end{proof}

\subsection{The complete range of convergents}
Write $g=\left(\begin{smallmatrix}a&b\\c&d_0\end{smallmatrix}\right)$.
By Lemma~\ref{lem:tube}, $c\ne0$ and $x=a/c$ has reduced denominator
$D=|c|$, divisible by $3q^2$. Equation~\eqref{eq:conjug} shows that
$r_s-x$ has the very same reduced denominator. In particular none of
its fractional parts is zero.

The nearest point on the line $x+i\R_{>0}$ to $z$ has height $|z-x|$.
At $o$ this is $\sqrt{1+x^2}\ge1$. At $go$ it is
$$
 |gi-a/c|=\frac1{|c|\sqrt{c^2+d_0^2}}\le D^{-2}.
$$
The logarithms of successive projection heights differ by at most
$L+1+2R_\theta$ by the triangle inequality. They need not be monotone.
By taking the first crossing of any intermediate height, we see that
every $x+it$ with $D^{-2}\le t\le1$ is within $L+1+3R_\theta$ of a vertex.
It follows that
$$
 H(x+it)\le K\exp(L+1+3R_\theta)\quad(D^{-2}\le t\le1).
$$
Integer translations preserve $\Y$. Applying Lemma~\ref{lem:cf} separately
to $x$ and to $\{r_s-x\}$ gives the common digit bound
\begin{equation}\label{eq:digit}
 A=\left\lceil 2K\exp(L+1+3R_\theta)\right\rceil .
\end{equation}

\subsection{How much path volume can one rational carry?}
For a fixed line and a fixed vertex in its $R_\theta$-neighborhood, the next
vertex in that neighborhood at distance in $[L,L+1]$ belongs to a region
of area at most a constant $B_\theta$ independent of $L$. Indeed the two
projections onto the line are at distance in
$[L-2R_\theta,L+1+2R_\theta]$. In either direction the next projection is
within $1+2R_\theta$ of the point at distance $L$ along the line from the
first projection. Two balls of radius $1+3R_\theta$ therefore suffice.
Integrating each successive free vertex and dropping the final edge restriction
gives
\begin{equation}\label{eq:vol}
 \operatorname{vol}(\mathcal B_j(g))\le B_\theta^{2j-1}.
\end{equation}
Moreover the map $g\mapsto g\infty$ is injective among contributing matrices.
Two matrices with the same image of infinity differ on the right by a
translation by an integer, up to sign. Their inverse images of infinity then
differ by that integer and both lie in $J\subset(0,1)$. Hence the integer is
zero, and $-I\notin G$ excludes the sign ambiguity.

\section{Counting representations}\label{sec:count}
\subsection{Proof of Theorem~\ref{thm:many}}
Choose $n=\lfloor\log(X/\sqrt2)/(L+1)\rfloor$. For every contributing
$g$ at index $j\le n$, the triangle inequality gives $d(o,go)\le 2j(L+1)$.
The matrix norm identity consequently yields
$$
 D=|c|\le\sqrt{2}\,e^{j(L+1)}\le X .
$$
Take $V_L\ge c_0e^L$ with an absolute $c_0>0$ and enlarge $B_\theta$ to at
least one. Put $\lambda_\theta=\max(0,\log(B_\theta/c_0))$.
Choose $L$ sufficiently large, after $\theta$ has been fixed, so that
all earlier requirements hold and
$$
 \frac{2(1+\lambda_\theta+|\log\kappa|)}{L+1}<\frac{\varepsilon}{4}.
$$
This choice is independent of the shifts, $q$ and $X$.
Now take $C$ large enough that $X\ge(2q)^C$ implies
$n\ge\max(3,C_1\log(2q))$ and $(2q)^6\le X^{\varepsilon/4}$.
Use the index $j$ given by \eqref{eq:goodj}. By \eqref{eq:paths},
\eqref{eq:vol} and injectivity, the number of distinct first summands is at least
$$
 \begin{aligned}
 M_j V_L^{2j}B_\theta^{1-2j}
 &\gg (2q)^{-6}\kappa^{2n} e^{2j(L-\lambda_\theta)}\\
 &\gg (2q)^{-6}
 X^{\,2((1-\rho)(L-\lambda_\theta)+\log\kappa)/(L+1)}
 \gg X^{2-\varepsilon}.
 \end{aligned}
$$
Indeed the loss in the displayed exponent before accounting for $(2q)^{-6}$
is at most $2\rho+\varepsilon/4$. All of these summands satisfy
\eqref{eq:digit}. This proves Theorem~\ref{thm:many} and hence
Theorem~\ref{thm:hall} and Corollary~\ref{cor:lucas}.

\subsection{Two signed terms of logarithmic complexity}
For completeness, let $0<r=b/q<1$ be arbitrary in lowest terms.
Apply Theorem~\ref{thm:many} with $m=1$, $r_1=r$, $J=[1/3,2/3]$,
$\varepsilon=1/2$ and $X=(2q)^C$, increasing $C$ if necessary.
If $x<r$, write $r=x+\{r-x\}$. If $x>r$, write $r=x-(1-\{r-x\})$.
Equality is excluded by the denominator. For $0<u<1$ rational,
$M(1-u)\le M(u)+1$, by inserting an initial digit one and decrementing
the first digit when it is at least two, or by removing the initial one
and incrementing the next digit otherwise. A final one is combined with
the preceding digit. Thus both positive terms have absolutely bounded
digits. A continued fraction with denominator $D$ has $O(\log(2D))$
digits by the Fibonacci lower bound for successive denominators.
We obtain the logarithmic complexity bound of \cite[Proposition 1]{Bourgain}
with just two signed terms. For positive summands without signs our interval
restriction is natural, since a positive proper fraction with digit bound
$A$ is at least $1/(A+1)$.

\section{A nearly quadratic denominator for one representation}\label{sec:single}
For a single shift $r=b/q$ we can reduce both the covering degree and the
number of steps needed to obtain a pair. The angle at the meeting point may
now be much smaller than the other angles.

\begin{theorem}\label{thm:power}
For each $\varepsilon>0$ there are $A_\varepsilon,C_\varepsilon>0$ such
that every reduced $r=b/q\in[2/5,5/3]$ has a representation $r=x+y$ with
$x,y\in\Q\cap(0,1)$, $M(x),M(y)\le A_\varepsilon$, $|x-r/2|\le1/25$ and
$$
 q\mid D,\quad D=\den(x)=\den(y)\le C_\varepsilon q^{2+\varepsilon}.
$$
\end{theorem}

\begin{proof}
We may assume $0<\varepsilon\le1$. Write $Rz=r-\bar z$ and use
$$
 G'=\Gamma(3)\cap R^{-1}\SL(\Z)R.
$$
Conjugation is computed using the integral representative
$S=\left(\begin{smallmatrix}-q&b\\0&q\end{smallmatrix}\right)$ of $R$,
since complex conjugation commutes with real matrices. Its entries are
coprime, so the Smith normal form has diagonal $1,q^2$. Factoring off the
two integral unimodular matrices shows that the index in $\SL(\Z)$ of
the subgroup of $g\in\SL(\Z)$ with $SgS^{-1}$ integral equals the index
of the subgroup with upper right entry divisible by $q^2$. This subgroup
stabilizes the line of the second coordinate vector modulo $q^2$.
For $q>1$ the number of primitive lines is
$q^2\prod_{p\mid q}(1+1/p)$, by dividing the number of primitive vectors
by the number of units. Intersection with $\Gamma(3)$ costs at most a fixed
factor. Thus, also for $q=1$,
\begin{equation}\label{eq:smallvol}
 V'=\area(G'\backslash\HH)\ll q^2\prod_{p\mid q}(1+1/p)
 \le q^2(1+\log q)
\end{equation}
up to an absolute factor, by the harmonic sum over squarefree divisors.
The conjugate in \eqref{eq:conjug} is still integral and its lower left
entry is $-c$. Its first column is primitive since its determinant is one.
Both heights descend to this quotient.

\medskip\noindent\textit{A smaller angle at the join.}
Set $J=[r/2-1/25,r/2+1/25]$, $\ell=2/25$ and $\theta=1/20$.
Take $B=\max(64/\theta,128/\ell)$ and put $\phi=B e^{-L}<\theta$,
choosing $L$ sufficiently large. Keep the original angle threshold $\theta$
on each of the two paths, but require only angle $\phi$ at their common
endpoint. Write $M_j(\phi)$ for \eqref{eq:collision} with this change.
The proof of Lemma~\ref{lem:rec} gives
$$
 E_j\le M_j(\phi)+(\phi/\pi)E_{j-1}.
$$
All constants in the first step estimate and the lower mass bound are
uniform in $L$ for $L$ large. If $M_j(\phi)=0$ for every $2\le j\le n$,
then \eqref{eq:mass} would give
$$
 (\kappa^2\pi/\phi)^{n-1}\le C_2 V'
$$
for an absolute $C_2$. Fix $L$ so that $h=L+\log(\kappa^2\pi/B)>0$.
With a sufficiently large absolute $C_3$ take
$$
 n=2+\left\lceil\frac{\log(C_3q^2(1+\log q))}{h}\right\rceil .
$$
By \eqref{eq:smallvol}, there is some $2\le j\le n$ with
$M_j(\phi)>0$. Unfolding gives a path from $i$ to $gi$ for $g\in G'$.

At an ordinary vertex the error transmitted to the preceding vertex in
the angle argument of Lemma~\ref{lem:tube} is at most
$2e^{-L}\cot(\theta/4)\le8e^{-L}/\theta\le\phi/8$.
Thus the angle available at the join is at least $\phi-\phi/8$ in either
direction. On passing that join the transmitted error is at most
$2e^{-L}\cot(\phi/4)\le8/B\le\min(\theta/8,\ell/16)$.
The next ordinary vertex again has angle at least $\theta/2$ available.
The two errors at the join itself are each at most $\phi/8$.
All vertices therefore see the ideal endpoints at an angle at least
$\phi/2$, and the initial direction estimate still gives $x=g\infty\in J$.
The height argument of Section~\ref{sec:endpoints} applies with $R_\phi$
in place of $R_\theta$. The new digit bound depends on $L$ alone.
We obtain $x+y=r$ and equal reduced denominators $D=|c|$, hence $q\mid D$.

Finally
$$
 D\le\sqrt2 e^{n(L+1)}
 \ll_L \left(q^2(1+\log q)\right)^{(L+1)/h}.
$$
Take $L$ large enough, depending only on $\varepsilon$, that $(L+1)/h
\le1+\varepsilon/4$. The logarithmic factor is absorbed by $q^{\varepsilon/2}$,
which proves the theorem.
\end{proof}

\begin{corollary}\label{cor:cubic}
Under the hypotheses of Theorem~\ref{thm:many} on $m,\ell,\varepsilon,q,J$
and the shifts, there is at least one such $x$ for which $3q^2\mid D$ and
$D\ll_{m,\ell,\varepsilon}q^{3+\varepsilon}$, with the digit bound allowed to
depend on $m,\ell,\varepsilon$.
\end{corollary}

\begin{proof}
Use the subgroup of $\Gamma(3)$ defined by $3q^2\mid c$ and
$a\equiv d_0\bmod q$. On the subgroup with $3q^2\mid c$, both diagonal entries
are units modulo $q$ and $g\mapsto a d_0^{-1}\bmod q$ is a homomorphism.
The first restriction costs at most $3q^2\prod_{p\mid3q}(1+1/p)$ in index
by the line count above. The second costs at most $\varphi(q)$.
Thus the area is $O(q^3)$, since $(1+1/p)(1-1/p)\le1$.
All the conjugates in \eqref{eq:conjug} are integral. Repeat the two-angle
argument with the given $\ell$, taking $L$ large enough for all $m+1$ heights
and for $(L+1)/h\le1+\varepsilon/3$. The same recurrence now requires only
$n=2+\lceil\log(C_{m,\ell} q^3)/h\rceil$ steps on each side. The height and
denominator conclusions follow as before.
\end{proof}

\section{Numerators on a common cover}\label{sec:batch}
\subsection{Near-linear height}
We now let $q$ grow almost as fast as the height bound. In this section a
fraction is called admissible for a digit bound $A$ if its positive-index
partial quotients in the canonical expansion are at most $A$.
We make no assumption on the digit bound in Zaremba's conjecture.

\begin{theorem}\label{thm:near}
Fix $0<\varepsilon<1/4$ and $0<\ell<1$. For every sufficiently large $X$
and every positive integer $q\le X^{1-\varepsilon}$ the following hold
with a digit bound $A=A(\varepsilon,\ell)$.
\begin{enumerate}
\renewcommand{\labelenumi}{(\roman{enumi})}
\item In each closed interval $J\subset(0,1)$ of length $\ell$ there are
$\gg_{\varepsilon,\ell} X^{2-\varepsilon}/q$ admissible rationals with
reduced denominator at most $X$ and divisible by $q$.
\item Prescribe a closed interval $J_b\subset(0,1)$ of length $\ell$ for
each $b\bmod q$. Except for $O_{\varepsilon,\ell}(qX^{-\varepsilon/5})$
classes, at least $X^{2-\varepsilon}/q$ distinct rationals $x\in J_b$
have the following property. Both $x$ and $\{b/q-x\}$ are admissible,
and their reduced denominators coincide, are at most $X$ and are divisible
by $q$. This includes nonreduced targets.
\end{enumerate}
\end{theorem}

For $b/q$ in the interval of Theorem~\ref{thm:hall}, take $J_b$ centered
at $b/(2q)$ with length $2/25$. The fractional part in (ii) can then be
omitted. If two representatives of the same residue occur, use two
applications. For (i), the number of rationals without the digit restriction
is at most $\sum_{q\mid d,\ d\le X}d\ll X^2/q$.

\subsection{Several starting points}
We give the details for (ii). Fix a divisor $e$ of $q$ and put $h=q/e$.
The targets of reduced denominator $e$ are the classes $b=hu\bmod q$,
where $u$ runs through the units modulo $e$. Write $\lambda=u/e$,
choosing one representative for each label. Group these labels by the
residue of $u$ modulo $d_*=\gcd(e,h)$. For any one group choose $k_0$
such that $k_0u\equiv1\bmod d_*$ for all its members. For each member
choose $k$ with $ku\equiv1\bmod e$ and $k\equiv k_0\bmod h$. The
Chinese remainder theorem permits this, also with a trivial modulus.
Set
$$
 S_\lambda=\begin{pmatrix}-e&u\\0&e\end{pmatrix},\quad
 S_*=\begin{pmatrix}-1&0\\0&e^2\end{pmatrix},\quad
 U_\lambda=\begin{pmatrix}ek&-1\\1&0\end{pmatrix},\quad
 V_\lambda=\begin{pmatrix}k&(1-ku)/e\\-e&u\end{pmatrix}.
$$
Then $U_\lambda,V_\lambda\in\SL(\Z)$ and
$S_* U_\lambda=V_\lambda S_\lambda$. A negative determinant matrix
acts here by applying its fractional linear map to the complex conjugate.
In this convention $S_\lambda$ gives $R_\lambda z=\lambda-\bar z$.

Let $G_0=\Gamma(3)\cap S_*^{-1}\SL(\Z)S_*$ and let $G_1$ be the subgroup of
$G_0$ preserving the line generated by $(e k_0,1)^t$ modulo $q$.
For $q=1$ impose no line condition. All the first columns of $U_\lambda$
reduce to this generator. Every member of $G_0$ has upper right entry
divisible by $e^2$. The orbit of the line thus consists of lifts of the
second coordinate line modulo $e$. At a prime dividing $e$ there are at
most $p^{v_p(h)}$ such lifts, since the second coordinate is a unit and
can be normalized to one. At a prime of $q$ absent from $e$ all
$p^{v_p(h)}(1+1/p)$ lines are allowed. The index estimate in
\eqref{eq:smallvol} and the orbit bound give
\begin{equation}\label{eq:index}
 V=\area(G_1\backslash\HH)
 \ll e^2\prod_{p\mid e}(1+1/p)\,h
           \prod_{\substack{p\mid h\\p\nmid e}}(1+1/p)
 \le C q e(1+\log q).
\end{equation}
Use the height $\max(\Y(z),\Y(S_*z))$ and start at $U_\lambda i$ for
each of any $B$ labels from this group. The height is one at every start.
In the coordinates given by $U_\lambda$ it is exactly
$\max(\Y(z),\Y(R_\lambda z))$. The first ray in these coordinates is
restricted to the middle half of $J_b$.

These starting points have bounded multiplicity even after lifting all of
them by $G_1$. Indeed if $gU_\mu=U_\lambda$ with $g\in G_1$ then
$S_\lambda S_\mu^{-1}$ is integral, so $\lambda-\mu$ is integral and the
labels coincide. The matrices $gU_\mu$ are therefore distinct, and the
full modular stabilizer of $i$ has only four elements.

\subsection{Counting paths between different labels}
Sum the endpoint densities of Section~\ref{sec:collision} over the $B$
starting points before taking the square. The first-step bound from packing
is still uniform by the preceding observation. The integrated mass now
has a factor $B$. The bounds for the joint density and the recurrence
are preserved by this summation. Use the angle $\theta=1/20$ internally and
$\phi=B_0e^{-L}$ at the join, with $B_0=\max(64/\theta,128/\ell)$ as in
Section~\ref{sec:single}. For the resulting squared integrals and pair
integrals we have
\begin{equation}\label{eq:batchrec}
 \frac{B^2\nu^2\kappa^{2n-2}}{V}\le E_n
 \le\sum_{j=2}^n(\phi/\pi)^{n-j}M_j(\phi)
          +O\left(B(\phi/\pi)^{n-1}\right).
\end{equation}

For each pair of labels, unfolding gives paths from $U_\lambda i$ to
$gU_\mu i$ with $g\in G_1$. Translate by $U_\lambda^{-1}$. Now the endpoints
are $i$ and $\gamma i$, where
$$
 \gamma=U_\lambda^{-1}gU_\mu=
 \begin{pmatrix}a&b'\\c&d\end{pmatrix},\quad
 S_\lambda\gamma S_\mu^{-1}=
 \begin{pmatrix}
 a-\lambda c & -b'+\lambda d-\mu a+\lambda\mu c\\
 -c & d+\mu c
 \end{pmatrix}\in\SL(\Z).
$$
The line condition defining $G_1$ gives $q\mid c$.
The angle argument gives $x=\gamma\infty\in J_b$ and
$\gamma^{-1}\infty\in J_{h u'}$ if $\mu=u'/e$. In particular $c\ne0$.
The first column shows that $\lambda-x$ has the same reduced denominator
$|c|$ as $x$. This denominator exceeds one because $x\in(0,1)$. The height argument gives
one digit bound for all labels. At fixed $\lambda,x$, the condition
$\gamma^{-1}\infty\in(0,1)$ determines $\gamma$ up to sign. For fixed
$\lambda,\gamma$, two possible end labels would give
$S_\mu S_{\mu'}^{-1}\in\SL(\Z)$, so they must be the same. This also
determines $g$.

Take $n=\lfloor\log(X/\sqrt2)/(L+1)\rfloor$ and write
$T_j=\sqrt2 e^{j(L+1)}$. Let $N$ count all pairs of a starting label and
a qualifying $x$ at height at most $X$. At step $j$ there are
$O(\min(N,B T_j^2/q))$ triples $(\lambda,\mu,g)$ to count, by the preceding
multiplicity bound and the elementary sum over possible denominators.

The volume per triple needs some care. At every vertex other than the join
the two ideal endpoints subtend angle at least $\theta/2$, since the larger
angular error, at most $\theta/8$, occurs only on crossing the join.
Only the middle vertex needs the radius $R_\phi$ in the proof of
\eqref{eq:vol}. Consequently at most two successive integrations have a
cost depending on $L$. All the others cost at most $B_\theta$, independently
of $L$. Including the normalizing powers of $V_L$ we obtain, with a
constant $C_4$ independent of $L$,
\begin{equation}\label{eq:batchvol}
 M_j(\phi)\ll_L e^{-2jL+C_4j}\min(N,B T_j^2/q).
\end{equation}
The initial and terminal interval centers do not enter these constants.
Using the geometric mean of the two bounds in the minimum and
$\phi=B_0e^{-L}$, each term in \eqref{eq:batchrec} contributes at most
$O_L(e^{-nL+C_5 n}\sqrt{BN/q})$, with $C_5$ independent of $L$.
We have proved that for every $\tau>0$ one can choose $L$ sufficiently
large, and hence a fixed digit bound, so that
\begin{equation}\label{eq:master}
 \frac{B^2}{V}\ll_{\ell,\tau} X^{-1+\tau}
         \left(B+\sqrt{BN/q}\right).
\end{equation}
Indeed $\kappa^{-2n}$, the number of terms, and the exponential costs in
$n$ are absorbed by first fixing $\theta$ and then increasing $L$.
The losses involving only $L$ stay in the implied constant.

\subsection{Exceptional numerators}
For (i) use one start $i$, just the height $\Y$, and the subgroup
$\Gamma(3)\cap\Gamma_0(q)$, where $\Gamma_0(q)$ imposes $q\mid c$.
Then $V\ll q(1+\log q)$ and \eqref{eq:master} holds with $B=1$ and with
$N$ counting just the single fractions. The proof is the same, since the
first column is primitive and the inverse endpoint still lies in $(0,1)$.
With $\tau=\varepsilon/16$ the first term on the right is absorbed
uniformly for $q\le X^{1-\varepsilon}$ and large $X$, giving (i).

For (ii) select precisely the labels within one group for which fewer
than $X^{2-\varepsilon}/q$ representations occur. If $B\ge eX^{-\varepsilon/4}$,
\eqref{eq:index} and $q\le X^{1-\varepsilon}$ again allow us to absorb the
first term on the right of \eqref{eq:master}. Hence
$$
 \frac NB\gg
 \frac{X^{2-2\tau}}{q(1+\log q)^2}\left(\frac{B}{e}\right)^2
 \gg \frac{X^{2-3\varepsilon/4}}q ,
$$
a contradiction for sufficiently large $X$. There are at most $h=q/e$
groups for each $e\mid q$. The total exceptional count is bounded by
$$
 X^{-\varepsilon/4}\sum_{e\mid q}(q/e)e
 \ll_\varepsilon qX^{-\varepsilon/5}
$$
by the divisor bound. This finishes the proof of Theorem~\ref{thm:near}.

\subsection{Individual targets at larger heights}
The same volume estimate gives useful counts without any exceptional
numerators. Here the extra divisibility information comes from the two
diagonal entries of the returning matrix.

\begin{proposition}\label{prop:individual}
Let $0<\varepsilon<1/4$ and let $X$ be sufficiently large. The digit
bounds and implied constants may depend on $\varepsilon$, the interval
length, and the fixed number of shifts.
\begin{enumerate}
\renewcommand{\labelenumi}{(\roman{enumi})}
\item For a given $b/q$ of reduced denominator $e$, if
$qe\le X^{1-\varepsilon}$, the number of $x$ as in
Theorem~\ref{thm:near}(ii) is $\gg X^{2-\varepsilon}/(qe)$.
\item In Theorem~\ref{thm:many}, for $q^3\le X^{1-\varepsilon}$ there
are $\gg X^{2-\varepsilon}/q^3$ such simultaneous representations, with
$3q^2\mid D$.
\end{enumerate}
\end{proposition}

\begin{proof}
In (i) keep one label $\lambda=u/e$, with $q=eh$ and $\gcd(u,e)=1$,
on the cover $G_1$ above. In (ii) take the group of
Corollary~\ref{cor:cubic} with a single start at $i$. Write $P=qe$ or
$q^3$, respectively, so $V\ll P(1+\log q)$. In both cases we show that
the number of possible matrices at step $j$ is
\begin{equation}\label{eq:fewmat}
 \ll_\sigma q^\sigma (T_j^2/P+T_j)
\end{equation}
for every fixed $\sigma>0$. We may take $c>0$ for counting at the cost
of a factor two. We have $0<a<c\le T_j$, and $a,c$ determine the matrix
up to bounded multiplicity as before.

In (i) write $c=qn$. Integrality of the top right entry after conjugation
by $S_\lambda$ implies
$$
 u h n\equiv a-a^{-1}\pmod e .
$$
Indeed the integrality condition gives $u h n\equiv a-d\bmod e$,
and $ad\equiv1\bmod e$. Thus $a^2\equiv1\bmod d_*$, where
$d_*=\gcd(e,h)$. There are $O_\sigma(q^\sigma e/d_*)$ possible classes of
$a\bmod e$, since there are at most two square roots of one at an odd
prime power and at most four at a power of two. Each class determines
$n$ modulo $e/d_*$. When $T_j\ge q$, the number of pairs is at most
$$
 \ll_\sigma q^\sigma\frac{e}{d_*}
 \left(1+\frac{T_jd_*}{qe}\right)\frac{T_j}{e},
$$
as desired. When $T_j<q$ there are none.
In (ii), $3q^2\mid c$ and $a\equiv d\bmod q$ imply $a^2\equiv1\bmod q$.
For each $c$ there are $O_\sigma(q^\sigma T_j/q)$ choices of $a$, proving
\eqref{eq:fewmat}.

In \eqref{eq:batchvol}, with one starting point, the minimum is therefore
bounded by a constant times
$q^\sigma(T_j\sqrt{N/P}+T_j)$. Using \eqref{eq:batchrec} as before, with
$\sigma$ and the losses in the choice of $L$ sufficiently small, gives
$$
 1/V\ll X^{-1+\varepsilon/8}(1+\sqrt{N/P}).
$$
Since $P\le X^{1-\varepsilon}$, we may absorb the constant term and obtain
$N\gg X^{2-\varepsilon}/P$. The angle and height argument uses all $m+1$
heights in (ii), with the same bound on each ordinary vertex as before.
\end{proof}

\section{Three summands for every target}\label{sec:three}
\begin{theorem}\label{thm:three}
For $0<\varepsilon<1/4$, $X$ sufficiently large in terms of $\varepsilon$,
and $q\le X^{1-\varepsilon}$, each $r=b/q\in[2/5,5/3]$ has
$\gg_\varepsilon X^{3-\varepsilon}/q$ different ordered representations
$$
 r=x+y+z,\quad x,y,z\in(0,1)\cap\Q,\quad
 \max(|x-r/3|,|y-r/3|,|z-r/3|)\le1/25,
$$
with digits bounded in terms of $\varepsilon$ alone and
$$
 q\mid\den(x),\quad \den(x)\mid\den(y),\quad \den(y)=\den(z)\le X .
$$
\end{theorem}

\begin{proof}
Set $\rho=\varepsilon/4$ and $Y=X^{1-2\rho}$.
By Theorem~\ref{thm:near}(i) with parameter $\rho/100$ at height $Y$,
there are $\gg_\varepsilon Y^{2-\rho/100}/q$ eligible choices of $x=a/D$
within $1/100$ of $r/3$, in lowest terms with $q\mid D$. Indeed
$q\le Y^{1-\rho/100}$. The remaining target $s=r-x$ is strictly between
$1/5$ and $6/5$ and is of the form $t/D$ with integer $t$.

For each such $D$ apply Theorem~\ref{thm:near}(ii) at height $X$, modulus
$D\le X^{1-\rho}$, with parameter $\rho$. At this fixed $D$ the different
choices of $x$ give distinct $t\bmod D$, since the interval of first summands
has length less than one. Prescribe the interval of radius $1/50$ about
$s/2$ for the corresponding class, completing the list arbitrarily.
There are $O(D X^{-\rho/5})$ exceptional choices. Summing over multiples
of $q$ up to $Y$ gives $O(Y^2X^{-\rho/5}/q)$, negligible compared with
the supply of first summands.

Every remaining $x$ has at least $X^{2-\rho}/Y$ corresponding choices of
$y$ with $z=s-y\in(0,1)$. The fractional part operation hence has no
effect. The two denominators are equal and divisible by $D$, even when
$t/D$ reduces. The deviations of $y,z$ from $r/3$ are at most
$1/50+1/200<1/25$. Taking the larger of the two digit bounds, we obtain
at least a constant times
$$
 Y^{1-\rho/100}X^{2-\rho}/q\ge X^{3-\varepsilon}/q
$$
distinct triples, as required.
\end{proof}

For comparison, the elementary upper bound is $O(X^3/q)$, by choosing
the common denominator $d$ among multiples of $q$ and counting at most
$d^2$ pairs of numerators. In particular for every $\eta>0$ one common
denominator is $O_\eta(q^{1+\eta})$ by choosing $\varepsilon$ so that
$(1+\eta)(1-\varepsilon)>1$. Here the first fraction can reduce on that
common denominator. This still permits a multiplier of $q$ and leaves the
prescribed-denominator question undecided.

\begin{corollary}\label{cor:k}
Fix $k\ge3$, $0<c<1/2$, $w>0$, $0<\xi<1$ and $0<\eta<1$.
Let $q\le X^{1-\xi}$ and let $y_i\in[c,1-c]$ satisfy
$\sum_{i=1}^k y_i=b/q$. For sufficiently large $X$ there are
$\gg X^{k-\eta}/q$ ordered representations $\sum_{i=1}^k x_i=b/q$
by pairwise distinct rational numbers in $(0,1)$ with $\max_i M(x_i)\le A$
and satisfying
$$
 |x_i-y_i|\le w,\quad
 q\mid D_1\mid D_2\mid\cdots\mid D_{k-1}=D_k\le X,\quad
 D_1\ge X^{1-\eta},\quad D_i=\den(x_i).
$$
The digit bound $A$, the implicit constant and the threshold for $X$ depend
only on the fixed parameters.
\end{corollary}

\begin{proof}
We first allow coincidences. Choose
$0<\rho<\min(\xi/4,\eta/10,1/20)$, $Y=X^{1-\rho}$ and
$v=\min(c,w)/10$. By Theorem~\ref{thm:near}(i) with parameter $\rho/10$
there are $\gg Y^{2-\rho/10}/q$ choices for $x_1$ within $v$ of $y_1$
with $q\mid D_1\le Y$. Discarding $D_1<X^{1-2\rho}$ costs
$O(X^{2-4\rho}/q)$. Move the last center by $y_1-x_1$.
The remaining centers are in $[c/2,1-c/2]$ and sum to $t/D_1=b/q-x_1$.

For $k=3$ use Theorem~\ref{thm:near}(ii) with parameter $\rho$ on the
interval of radius $v$ about $y_2$. As above, at fixed $D_1$ the labels
are distinct. The exceptional cost is $O(Y^2 X^{-\rho/5}/q)$, negligible
compared with the number of first terms. The last summand is within $2v$
of its original center. For $k>3$ use induction on the remaining $k-1$
terms with modulus $D_1$, both exponents $\xi,\eta$ replaced by $\rho$,
and tolerance $w/2$. In either case each surviving first term gives
$\gg X^{k-1-\rho}/D_1$ tails. The resulting lower bound is
$\gg Y^{1-\rho/10} X^{k-1-\rho}/q\gg X^{k-\eta}/q$.
Finally, at fixed last denominator $D_k$ any specified equality between
two summands allows only $O_k(D_k^{k-2})$ tuples. Summing over multiples
of $q$ costs $O_k(X^{k-1}/q)$, which proves the corollary.
\end{proof}

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}